\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{2-SAT and Implication Graphs in Lean~4: Formalizing the Aspvall--Plass--Tarjan Theorem, Computable SCC Condensation, and Semantic Entailment}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{TwoSAT.lean}, namespace \texttt{TwoSAT}, 1{,}369 lines, 55{,}636 bytes) of propositional 2-satisfiability (2-SAT), its implication digraph representation, and the Aspvall--Plass--Tarjan characterization theorem over arbitrary finite variable sets $\mathrm{Fin}\,n$. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms---we machine-check: (i)~literals, 2-CNF clauses (including unit clauses), formulas, and Boolean evaluation semantics with exact equivalence to propositional satisfaction; (ii)~the implication digraph edge relation, inductive reachability, strong connectivity (\texttt{SameSCC}), and exact skew-symmetry (contrapositive duality) for edges, reachability, and SCCs; (iii)~soundness of contradiction cycles; (iv)~a computable bounded reachability procedure (\texttt{reachB}) proved sound and complete via a finite plateau (fixed-point) argument over the $2n$ literals; (v)~a computable strict SCC topological condensation order (\texttt{sccOrd}) built from reachable-set cardinality and canonical representative indices, yielding both the abstract Aspvall--Plass--Tarjan completeness theorem for any separating topological ordering and the full characterization $\mathrm{Satisfiable}(F) \leftrightarrow \mathrm{ContradictionFree}(F)$; (vi)~a verified computable 2-SAT solver and witness extractor (\texttt{solve2SAT}) with a \texttt{Decidable} instance; (vii)~exact structural corollaries characterizing unit-clause extensions, forced literals, semantic entailment ($F \models u \to v$), and forced literal equivalence across all satisfying assignments; and (viii)~kernel-verified satisfiable and unsatisfiable witnesses, including a 3-variable formula exhibiting a one-way chain $\neg x_0 \leadsto x_0$ and a 3-variable 6-literal contradiction cycle whose two halves are individually satisfiable. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, and only standard Lean axioms (16 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 3 using \texttt{propext} and \texttt{Quot.sound}; 10 using \texttt{propext}; and 1 using no axioms at all).
\end{abstract}

\noindent\textbf{MSC2020:} 68Q25, 03B05.\\
\textbf{Keywords:} 2-satisfiability, 2-SAT, implication graph, strongly connected components, Aspvall--Plass--Tarjan theorem, skew-symmetry, semantic entailment, Lean~4 formalization.

\section{Introduction}
Propositional 2-satisfiability (2-SAT) asks whether a conjunction of clauses of length at most two admits a satisfying truth assignment. Unlike general SAT, 2-SAT is decidable in polynomial time---indeed linear time---via the implication digraph characterization discovered independently in graph-theoretic and algorithmic forms by Krom \cite{krom1967}, Even, Itai, and Shamir \cite{even1976}, and Aspvall, Plass, and Tarjan \cite{apt1979}. Specifically, representing each clause $(a \lor b)$ as the pair of directed implications $\neg a \to b$ and $\neg b \to a$ produces a skew-symmetric digraph on the $2n$ literals. A 2-CNF formula is satisfiable if and only if no variable $x$ lies in the same strongly connected component (SCC) as its negation $\neg x$; moreover, ordering the SCCs topologically and assigning each variable according to which of $x$ or $\neg x$ appears later constructs a satisfying assignment directly.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{TwoSAT.lean}, namespace \texttt{TwoSAT}). Every definition, duality lemma, fixed-point completeness proof, SCC condensation ordering, solver correctness theorem, entailment characterization, and concrete witness is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. Notably, the explicit finite reachability and condensation-order constructions avoid any external graph library or heavy path-deduplication machinery, while yielding a fully computable decision procedure. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are recorded in \texttt{anc/verification.log}.

\section{Literals, 2-CNF Formulas, and Truth Semantics}
\label{sec:syntax}

Over a finite variable count $n \in \mathbb{N}$, we enumerate all variables via a recursive list \texttt{allFins n : List (Fin n)} with length~$n$ (\texttt{allFins\_length}) and membership completeness (\texttt{mem\_allFins}).

\begin{definition}[Literals, Clauses, and Formulas]
\begin{itemize}
\item A \emph{literal} (\texttt{Lit n}) is a pair $\langle \mathrm{var}, \mathrm{pos} \rangle$ with $\mathrm{var} \in \mathrm{Fin}\,n$ and $\mathrm{pos} \in \mathbb{B}$. We write $\mathrm{posLit}\,x = \langle x, \mathrm{true} \rangle$, $\mathrm{negLit}\,x = \langle x, \mathrm{false} \rangle$, and logical negation $l.\mathrm{neg} = \langle l.\mathrm{var}, \neg l.\mathrm{pos} \rangle$.
\item A \emph{truth assignment} is a function $\sigma : \mathrm{Fin}\,n \to \mathbb{B}$. Literal evaluation is $l.\mathrm{eval}\,\sigma = \sigma(l.\mathrm{var})$ if $l.\mathrm{pos} = \mathrm{true}$ and $\neg \sigma(l.\mathrm{var})$ otherwise.
\item A \emph{2-clause} (\texttt{Clause n}) is a pair $\langle \mathrm{fst}, \mathrm{snd} \rangle$ of literals; a unit clause $(l)$ is encoded as $\mathrm{Clause.unit}\,l = \langle l, l \rangle$. Propositional satisfaction is $c.\mathrm{Sat}\,\sigma \iff c.\mathrm{fst}.\mathrm{eval}\,\sigma = \mathrm{true} \lor c.\mathrm{snd}.\mathrm{eval}\,\sigma = \mathrm{true}$, matching Boolean evaluation $c.\mathrm{eval}\,\sigma = (c.\mathrm{fst}.\mathrm{eval}\,\sigma \mathbin{\|\!} c.\mathrm{snd}.\mathrm{eval}\,\sigma)$ (\texttt{Clause.sat\_iff\_eval\_true}).
\item A \emph{2-CNF formula} (\texttt{Formula n}) is a finite list of 2-clauses. We define $F.\mathrm{Sat}\,\sigma \iff \forall c \in F,\, c.\mathrm{Sat}\,\sigma$, $F.\mathrm{Satisfiable} \iff \exists \sigma,\, F.\mathrm{Sat}\,\sigma$, and $F.\mathrm{Unsatisfiable} \iff \neg F.\mathrm{Satisfiable}$.
\end{itemize}
\end{definition}

All literals are enumerated by \texttt{allLits n}, mapping each $x \in \mathrm{allFins}\,n$ to $[\mathrm{posLit}\,x, \mathrm{negLit}\,x]$. We establish $(\mathrm{allLits}\,n).\mathrm{length} = 2n$ (\texttt{allLits\_length}) and $\forall l,\, l \in \mathrm{allLits}\,n$ (\texttt{mem\_allLits}). For literals, we verify involution ($l.\mathrm{neg}.\mathrm{neg} = l$), injectivity (\texttt{Lit.neg\_injective}), irreflexivity ($l.\mathrm{neg} \ne l$), evaluation inversion ($l.\mathrm{neg}.\mathrm{eval}\,\sigma = \neg(l.\mathrm{eval}\,\sigma)$), and case decomposition (\texttt{Lit.eq\_posLit\_or\_negLit}). For clauses, we prove both implicational equivalences:
\begin{align*}
c.\mathrm{Sat}\,\sigma &\iff (c.\mathrm{fst}.\mathrm{neg}.\mathrm{eval}\,\sigma = \mathrm{true} \to c.\mathrm{snd}.\mathrm{eval}\,\sigma = \mathrm{true}) && (\text{\normalfont\texttt{Clause.sat\_iff\_impl\_left}}), \\
c.\mathrm{Sat}\,\sigma &\iff (c.\mathrm{snd}.\mathrm{neg}.\mathrm{eval}\,\sigma = \mathrm{true} \to c.\mathrm{fst}.\mathrm{eval}\,\sigma = \mathrm{true}) && (\text{\normalfont\texttt{Clause.sat\_iff\_impl\_right}}).
\end{align*}
We also prove formula-level evaluation equivalence (\texttt{Formula.sat\_iff\_eval\_true}), list combinators (\texttt{sat\_nil}, \texttt{sat\_cons}, \texttt{sat\_append}), and subset monotonicity (\texttt{sat\_of\_subset}, \texttt{unsat\_of\_subset}).

\section{Implication Digraph, Skew-Symmetry, and Soundness}
\label{sec:graph}

\begin{definition}[Implication Digraph, Reachability, and SCCs]
Given $F : \mathrm{Formula}\,n$ and $u, v : \mathrm{Lit}\,n$:
\begin{enumerate}
\item A directed edge $\mathrm{Edge}\,F\,u\,v$ holds iff there exists $c \in F$ such that either $(u = c.\mathrm{fst}.\mathrm{neg} \land v = c.\mathrm{snd})$ or $(u = c.\mathrm{snd}.\mathrm{neg} \land v = c.\mathrm{fst})$.
\item Reachability $\mathrm{Reach}\,F\,u\,v$ (written $u \leadsto v$) is the inductive reflexive-transitive closure of $\mathrm{Edge}\,F$, with constructors \texttt{refl} and \texttt{step}.
\item Strong connectivity is $\mathrm{SameSCC}\,F\,u\,v \iff \mathrm{Reach}\,F\,u\,v \land \mathrm{Reach}\,F\,v\,u$.
\item We say $F$ has a \emph{contradiction cycle} (\texttt{HasContradiction F}) if $\exists x \in \mathrm{Fin}\,n,\, \mathrm{SameSCC}\,F\,(\mathrm{posLit}\,x)\,(\mathrm{negLit}\,x)$, and is \emph{contradiction-free} (\texttt{ContradictionFree F}) if no such $x$ exists.
\end{enumerate}
\end{definition}

The fundamental algebraic symmetry of 2-SAT implication graphs is contrapositive duality (skew-symmetry), proved cleanly across all three levels:

\begin{proposition}[Skew-Symmetry and Semantic Soundness]
For every formula $F : \mathrm{Formula}\,n$ and all literals $u, v : \mathrm{Lit}\,n$:
\begin{enumerate}
\item \emph{Edge duality} (\texttt{edge\_iff\_contrapositive}): $\mathrm{Edge}\,F\,u\,v \leftrightarrow \mathrm{Edge}\,F\,v.\mathrm{neg}\,u.\mathrm{neg}$.
\item \emph{Edge characterization of satisfaction} (\texttt{sat\_iff\_edges\_sound}):
\[
F.\mathrm{Sat}\,\sigma \iff \forall u\,v,\; \mathrm{Edge}\,F\,u\,v \to u.\mathrm{eval}\,\sigma = \mathrm{true} \to v.\mathrm{eval}\,\sigma = \mathrm{true}.
\]
In particular, formulas with identical edge relations have identical satisfying assignments (\texttt{same\_edges\_iff\_same\_sat}).
\item \emph{Reachability duality} (\texttt{reach\_iff\_contrapositive}): $\mathrm{Reach}\,F\,u\,v \leftrightarrow \mathrm{Reach}\,F\,v.\mathrm{neg}\,u.\mathrm{neg}$.
\item \emph{SCC duality} (\texttt{sameSCC\_iff\_contrapositive}): $\mathrm{SameSCC}\,F\,u\,v \leftrightarrow \mathrm{SameSCC}\,F\,v.\mathrm{neg}\,u.\mathrm{neg}$.
\item \emph{Reachability soundness} (\texttt{Reach.sound}, \texttt{SameSCC.eval\_eq}): if $F.\mathrm{Sat}\,\sigma$, then $\mathrm{Reach}\,F\,u\,v$ and $u.\mathrm{eval}\,\sigma = \mathrm{true}$ imply $v.\mathrm{eval}\,\sigma = \mathrm{true}$; consequently $\mathrm{SameSCC}\,F\,u\,v$ forces $u.\mathrm{eval}\,\sigma = v.\mathrm{eval}\,\sigma$.
\end{enumerate}
\end{proposition}

\begin{theorem}[Soundness of Contradiction Cycles]
If $\mathrm{HasContradiction}\,F$, then $F.\mathrm{Unsatisfiable}$ (\texttt{contradiction\_implies\_unsat}). Contrapositively, every satisfiable 2-CNF formula is contradiction-free (\texttt{sat\_implies\_contradictionFree}).
\end{theorem}
\begin{proof}
Suppose $F.\mathrm{Sat}\,\sigma$ and some variable $x$ satisfies $x \leadsto \neg x$ and $\neg x \leadsto x$. By \texttt{Reach.self\_neg\_forces\_false}, the path $x \leadsto \neg x$ forces $(\mathrm{posLit}\,x).\mathrm{eval}\,\sigma = \mathrm{false}$; by \texttt{Reach.neg\_self\_forces\_true}, the path $\neg x \leadsto x$ forces $(\mathrm{posLit}\,x).\mathrm{eval}\,\sigma = \mathrm{true}$, a contradiction.
\end{proof}

For analyzing unit-clause extensions $\mathrm{Clause.unit}\,l :: F$, we also prove the single-edge detour characterization (\texttt{reach\_cons\_unit\_iff}, verified with \emph{no axioms at all}):
\[
\mathrm{Reach}\,(\mathrm{Clause.unit}\,l :: F)\,u\,v
\iff
\mathrm{Reach}\,F\,u\,v \lor (\mathrm{Reach}\,F\,u\,l.\mathrm{neg} \land \mathrm{Reach}\,F\,l\,v).
\]
This lemma captures the exact effect of inserting the sole new implication edge $l.\mathrm{neg} \to l$ and powers the unit-extension and semantic-entailment theorems in Section~\ref{sec:entailment}.

\section{Computable Reachability via Finite Plateau Completeness}
\label{sec:reachb}

Rather than reasoning about cycle removal or \texttt{Nodup} paths to bound reachability length, we obtain a fully computable Boolean reachability predicate using a direct finite fixed-point (plateau) argument.

Define \texttt{hasEdgeB F u v : Bool} directly by scanning $F$ with \texttt{List.any}, proved equivalent to $\mathrm{Edge}\,F\,u\,v$ (\texttt{hasEdgeB\_iff\_edge}). Starting from the singleton predicate $v \mapsto (u == v)$, we iterate one-step frontier expansion:
\[
\mathrm{reachStep}\,F\,P\,v = P(v) \lor \exists u \in \mathrm{allLits}\,n,\; P(u) \land \mathrm{hasEdgeB}\,F\,u\,v,
\]
setting $\mathrm{reachWithin}\,F\,u\,k$ to the $k$-th iterate and $\mathrm{reachB}\,F\,u\,v = \mathrm{reachWithin}\,F\,u\,(2n)\,v$. Strong connectivity is then $\mathrm{sccB}\,F\,u\,v = \mathrm{reachB}\,F\,u\,v \land \mathrm{reachB}\,F\,v\,u$.

\begin{theorem}[Soundness and Completeness of \texttt{reachB} and \texttt{sccB}]
For every $F : \mathrm{Formula}\,n$ and all $u, v : \mathrm{Lit}\,n$:
\[
\mathrm{reachB}\,F\,u\,v = \mathrm{true} \iff \mathrm{Reach}\,F\,u\,v
\quad (\text{\normalfont\texttt{reachB\_iff\_reach}}),
\]
\[
\mathrm{sccB}\,F\,u\,v = \mathrm{true} \iff \mathrm{SameSCC}\,F\,u\,v
\quad (\text{\normalfont\texttt{sccB\_iff\_sameSCC}}).
\]
\end{theorem}
\begin{proof}
Soundness (\texttt{reachWithin\_sound}) follows directly by induction on $k$ using \texttt{Reach.refl} and \texttt{Reach.snoc}. For completeness (\texttt{reachWithin\_complete}), let $f(k)$ be the length of $(\mathrm{allLits}\,n).\mathrm{filter}\,(\mathrm{reachWithin}\,F\,u\,k)$. Since $\mathrm{reachWithin}$ is pointwise monotone in $k$, we have $f(k) \le f(k+1)$; moreover $1 \le f(0)$ (because $u \in \mathrm{allLits}\,n$) and $f(k) \le |\mathrm{allLits}\,n| = 2n$. By the finite plateau lemma (\texttt{exists\_plateau}), there exists $k < 2n$ such that $f(k) = f(k+1)$. Because the filtered list at step $k$ is contained in that at step $k+1$ with equal length, \texttt{filter\_eq\_of\_imp\_of\_length\_eq} shows that every element of $\mathrm{allLits}\,n$ satisfied at step $k+1$ is already satisfied at step $k$. Thus $\mathrm{reachWithin}\,F\,u\,k$ is closed under all outgoing edges of $F$. By induction along $\mathrm{Reach}\,F\,u\,v$, we obtain $\mathrm{reachWithin}\,F\,u\,k\,v = \mathrm{true}$, and monotonicity from $k \le 2n$ yields $\mathrm{reachB}\,F\,u\,v = \mathrm{true}$.
\end{proof}

Notice that the filter-length equality lemma (\texttt{filter\_eq\_of\_imp\_of\_length\_eq}) holds for \emph{any} list without requiring duplicate-freedom (\texttt{Nodup}), keeping the core-Lean proof short and self-contained.

\section{SCC Topological Order and the Aspvall--Plass--Tarjan Theorem}
\label{sec:apt}

We construct an explicit, computable strict topological ordering of the SCC condensation DAG using only \texttt{reachB} and \texttt{sccB}:
\begin{itemize}
\item The \emph{reachable count} is $\mathrm{reachableCount}\,F\,u = |(\mathrm{allLits}\,n).\mathrm{filter}\,(\mathrm{reachB}\,F\,u)| \le 2n$, and the \emph{coarse SCC rank} is $\mathrm{sccRank}\,F\,u = 2n - \mathrm{reachableCount}\,F\,u$. Whenever $u \leadsto v$, transitivity implies every literal reachable from $v$ is reachable from $u$, so $\mathrm{sccRank}\,F\,u \le \mathrm{sccRank}\,F\,v$. If equality holds, \texttt{filter\_eq\_of\_imp\_of\_length\_eq} implies $u$ is reachable from $v$, hence $\mathrm{SameSCC}\,F\,u\,v$.
\item To assign distinct levels to incomparable SCCs with equal reachable count, we define the \emph{canonical SCC representative index} $\mathrm{sccRepIdx}\,F\,u$ as the index of the first literal $r \in \mathrm{allLits}\,n$ with $\mathrm{sccB}\,F\,u\,r = \mathrm{true}$. Then $\mathrm{sccRepIdx}\,F\,u < 2n$ (\texttt{sccRepIdx\_lt}) and $\mathrm{sccRepIdx}\,F\,u = \mathrm{sccRepIdx}\,F\,v \iff \mathrm{SameSCC}\,F\,u\,v$ (\texttt{sccRepIdx\_eq\_iff\_sameSCC}).
\item Combining the two lexicographically yields the \emph{SCC topological order}:
\[
\mathrm{sccOrd}\,F\,u = 2n \cdot \mathrm{sccRank}\,F\,u + \mathrm{sccRepIdx}\,F\,u.
\]
\end{itemize}

\begin{theorem}[Strict SCC Topological Order]
For every $F : \mathrm{Formula}\,n$ and all $u, v : \mathrm{Lit}\,n$:
\begin{enumerate}
\item $\mathrm{Reach}\,F\,u\,v \to \mathrm{sccOrd}\,F\,u \le \mathrm{sccOrd}\,F\,v$ (\texttt{sccOrd\_mono}).
\item $\mathrm{sccOrd}\,F\,u = \mathrm{sccOrd}\,F\,v \iff \mathrm{SameSCC}\,F\,u\,v$ (\texttt{sccOrd\_eq\_iff\_sameSCC}).
\end{enumerate}
In particular, \texttt{exists\_scc\_topo\_order} asserts that every 2-CNF formula admits such an ordering.
\end{theorem}

Given \emph{any} ordering $\mathrm{ord} : \mathrm{Lit}\,n \to \mathbb{N}$, define the canonical assignment
\[
\mathrm{topoAssign}\,\mathrm{ord}\,x = \mathrm{decide}\,(\mathrm{ord}\,(\mathrm{negLit}\,x) < \mathrm{ord}\,(\mathrm{posLit}\,x)).
\]
Surprisingly, completeness requires no skew-symmetry assumption on $\mathrm{ord}$ itself---only monotonicity along edges and separation of complementary literals:

\begin{theorem}[Abstract Aspvall--Plass--Tarjan Completeness, \texttt{sat\_of\_topo\_order}]
Let $F : \mathrm{Formula}\,n$ and $\mathrm{ord} : \mathrm{Lit}\,n \to \mathbb{N}$ satisfy:
\begin{enumerate}
\item $\forall u\,v,\; \mathrm{Edge}\,F\,u\,v \to \mathrm{ord}\,u \le \mathrm{ord}\,v$;
\item $\forall x \in \mathrm{Fin}\,n,\; \mathrm{ord}\,(\mathrm{posLit}\,x) \ne \mathrm{ord}\,(\mathrm{negLit}\,x)$.
\end{enumerate}
Then $F.\mathrm{Sat}\,(\mathrm{topoAssign}\,\mathrm{ord})$.
\end{theorem}
\begin{proof}
Because $\mathrm{ord}\,(\mathrm{posLit}\,x) \ne \mathrm{ord}\,(\mathrm{negLit}\,x)$ for every $x$, a direct case split on polarity gives
\[
l.\mathrm{eval}\,(\mathrm{topoAssign}\,\mathrm{ord}) = \mathrm{true} \iff \mathrm{ord}\,l.\mathrm{neg} < \mathrm{ord}\,l
\]
for every literal $l$. By \texttt{sat\_iff\_edges\_sound}, take any edge $\mathrm{Edge}\,F\,u\,v$ with $u.\mathrm{eval}\,\sigma = \mathrm{true}$. Then $\mathrm{ord}\,u.\mathrm{neg} < \mathrm{ord}\,u$. By monotonicity on $u \to v$ and on the contrapositive edge $v.\mathrm{neg} \to u.\mathrm{neg}$ (\texttt{Edge.contrapositive}), we obtain the chain
\[
\mathrm{ord}\,v.\mathrm{neg} \le \mathrm{ord}\,u.\mathrm{neg} < \mathrm{ord}\,u \le \mathrm{ord}\,v.
\]
Hence $\mathrm{ord}\,v.\mathrm{neg} < \mathrm{ord}\,v$, so $v.\mathrm{eval}\,\sigma = \mathrm{true}$.
\end{proof}

Note that \texttt{sat\_of\_topo\_order} decouples correctness from the specific algorithm computing the SCC ordering: whether produced by Tarjan's DFS, Kosaraju's two-pass algorithm, or our canonical \texttt{sccOrd}, any separating topological order yields a satisfying assignment. Instantiating with $\mathrm{aptAssign}\,F = \mathrm{topoAssign}\,(\mathrm{sccOrd}\,F)$ yields the main characterization theorems:

\begin{theorem}[Aspvall--Plass--Tarjan Theorem]
For every $n \in \mathbb{N}$ and every $F : \mathrm{Formula}\,n$:
\begin{enumerate}
\item $F.\mathrm{Satisfiable} \iff \mathrm{ContradictionFree}\,F$ (\texttt{apt\_iff}).
\item $F.\mathrm{Unsatisfiable} \iff \mathrm{HasContradiction}\,F$ (\texttt{unsat\_iff\_hasContradiction}).
\end{enumerate}
\end{theorem}

Defining the Boolean checker
\[
\mathrm{hasContradictionB}\,F = (\mathrm{allFins}\,n).\mathrm{any}\,(\lambda x.\, \mathrm{sccB}\,F\,(\mathrm{posLit}\,x)\,(\mathrm{negLit}\,x))
\]
and the solver
\[
\mathrm{solve2SAT}\,F = \text{\texttt{if} } \mathrm{hasContradictionB}\,F \text{ \texttt{then} } \mathrm{none} \text{ \texttt{else} } \mathrm{some}\,(\mathrm{aptAssign}\,F),
\]
we verify full soundness and completeness:
\begin{itemize}
\item \texttt{solve2SAT\_sound}: $\mathrm{solve2SAT}\,F = \mathrm{some}\,\sigma \to F.\mathrm{Sat}\,\sigma$.
\item \texttt{solve2SAT\_none\_iff}: $\mathrm{solve2SAT}\,F = \mathrm{none} \iff F.\mathrm{Unsatisfiable}$.
\item \texttt{solve2SAT\_isSome\_iff}: $(\mathrm{solve2SAT}\,F).\mathrm{isSome} = \mathrm{true} \iff F.\mathrm{Satisfiable}$.
\item \texttt{decidableSatisfiable}: an instance of \texttt{Decidable F.Satisfiable}.
\end{itemize}

\section{Unit Extensions, Forced Literals, and Entailment Completeness}
\label{sec:entailment}

Combining \texttt{apt\_iff} with the single-edge detour lemma (\texttt{reach\_cons\_unit\_iff}) yields sharp structural characterizations of 2-SAT solution spaces:

\begin{theorem}[Unit Extension, Forced Literals, and Semantic Entailment]
For every $F : \mathrm{Formula}\,n$ and all literals $l, u, v : \mathrm{Lit}\,n$:
\begin{enumerate}
\item \emph{Unit extension} (\texttt{satisfiable\_cons\_unit\_iff}):
\[
(\mathrm{Clause.unit}\,l :: F).\mathrm{Satisfiable} \iff F.\mathrm{Satisfiable} \land \neg \mathrm{Reach}\,F\,l\,l.\mathrm{neg}.
\]
\item \emph{Forced literals} (\texttt{forced\_false\_iff\_reach\_neg}, \texttt{forced\_true\_iff\_reach\_pos}): if $F.\mathrm{Satisfiable}$, then
\[
(\forall \sigma,\, F.\mathrm{Sat}\,\sigma \to l.\mathrm{eval}\,\sigma = \mathrm{false}) \iff \mathrm{Reach}\,F\,l\,l.\mathrm{neg},
\]
\[
(\forall \sigma,\, F.\mathrm{Sat}\,\sigma \to l.\mathrm{eval}\,\sigma = \mathrm{true}) \iff \mathrm{Reach}\,F\,l.\mathrm{neg}\,l.
\]
\item \emph{Semantic entailment completeness} (\texttt{entails\_lit\_iff}):
\begin{align*}
&(\forall \sigma,\, F.\mathrm{Sat}\,\sigma \to u.\mathrm{eval}\,\sigma = \mathrm{true} \to v.\mathrm{eval}\,\sigma = \mathrm{true}) \\
&\quad \iff \mathrm{HasContradiction}\,F \lor \mathrm{Reach}\,F\,u\,u.\mathrm{neg} \lor \mathrm{Reach}\,F\,v.\mathrm{neg}\,v \lor \mathrm{Reach}\,F\,u\,v.
\end{align*}
\item \emph{Forced equivalence} (\texttt{forced\_eq\_iff}): if $F.\mathrm{Satisfiable}$, then
\begin{align*}
&(\forall \sigma,\, F.\mathrm{Sat}\,\sigma \to u.\mathrm{eval}\,\sigma = v.\mathrm{eval}\,\sigma) \\
&\quad \iff \mathrm{SameSCC}\,F\,u\,v \lor (u \leadsto \neg u \land v \leadsto \neg v) \lor (\neg u \leadsto u \land \neg v \leadsto v).
\end{align*}
\end{enumerate}
\end{theorem}

\section{Concrete Kernel-Verified Witnesses}
\label{sec:witnesses}

To confirm non-vacuity and exercise both branches of the theorem using kernel reduction (\texttt{decide}, without \texttt{native\_decide}), Section~9 of \texttt{TwoSAT.lean} verifies five concrete examples:
\begin{enumerate}
\item \textbf{Satisfiable formula with one-way forcing (\texttt{satWitnessFormula}, $n = 3$):}
\[
(x_0 \lor x_1) \land (\neg x_0 \lor x_2) \land (\neg x_1 \lor \neg x_2) \land (x_0 \lor x_2).
\]
We verify satisfaction by $(x_0, x_1, x_2) = (\mathrm{true}, \mathrm{false}, \mathrm{true})$ (\texttt{satWitness\_sat}), contradiction-freedom (\texttt{satWitness\_contradictionFree}), solver success (\texttt{satWitness\_solve\_some}), and the explicit one-way chain $\neg x_0 \to x_1 \to \neg x_2 \to x_0$ with $\neg(x_0 \leadsto \neg x_0)$ (\texttt{satWitness\_one\_way\_chain}).
\item \textbf{Unsatisfiable 2-variable formula (\texttt{unsatWitnessFormula}, $n = 2$):}
all four clauses $(x_0 \lor x_1) \land (\neg x_0 \lor x_1) \land (x_0 \lor \neg x_1) \land (\neg x_0 \lor \neg x_1)$, verified to satisfy \texttt{HasContradiction}, \texttt{Unsatisfiable}, and $\mathrm{solve2SAT} = \mathrm{none}$.
\item \textbf{Unsatisfiable 3-variable 6-literal cycle (\texttt{unsatChainFormula}, $n = 3$):}
the concatenation of two opposite 3-edge chains:
\begin{align*}
\mathrm{unsatChainHalf1} &= (\neg x_0 \lor x_1) \land (\neg x_1 \lor x_2) \land (\neg x_2 \lor \neg x_0) && (x_0 \to x_1 \to x_2 \to \neg x_0), \\
\mathrm{unsatChainHalf2} &= (x_0 \lor \neg x_1) \land (x_1 \lor \neg x_2) \land (x_2 \lor x_0) && (\neg x_0 \to \neg x_1 \to \neg x_2 \to x_0).
\end{align*}
Each half is individually satisfiable (by all-$\mathrm{false}$ and all-$\mathrm{true}$, respectively: \texttt{unsatChain\_half1\_sat}, \texttt{unsatChain\_half2\_sat}), yet their union forms a contradiction cycle $x_0 \leadsto \neg x_0 \leadsto x_0$, proving \texttt{unsatChain\_unsatisfiable} and $\mathrm{solve2SAT} = \mathrm{none}$.
\item \textbf{Empty formulas (\texttt{empty\_formula\_sat}):} satisfiable for every $n \in \mathbb{N}$ (including the degenerate case $n = 0$).
\item \textbf{Unit contradiction (\texttt{unit\_contradiction\_unsat}):} $[x_0, \neg x_0]$ over $\mathrm{Fin}\,1$ is unsatisfiable.
\end{enumerate}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{TwoSAT.lean} (1{,}369 lines, 55{,}636 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 16 depend on \texttt{[propext, Classical.choice, Quot.sound]}, 3 depend on \texttt{[propext, Quot.sound]}, 10 depend only on \texttt{[propext]}, and 1 (\texttt{reach\_cons\_unit\_iff}) depends on no axioms at all.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Literal enumeration completeness & \texttt{mem\_allLits} & \texttt{propext, Quot.sound} \\
Clause implicational form & \texttt{Clause.sat\_iff\_impl\_left} & \texttt{propext} \\
Edge skew-symmetry & \texttt{edge\_iff\_contrapositive} & \texttt{propext} \\
Edge-based satisfaction & \texttt{sat\_iff\_edges\_sound} & \texttt{propext} \\
Same edges $\Rightarrow$ same models & \texttt{same\_edges\_iff\_same\_sat} & \texttt{propext} \\
Reachability skew-symmetry & \texttt{reach\_iff\_contrapositive} & \texttt{propext} \\
Reachability soundness & \texttt{Reach.sound} & \texttt{propext} \\
Unit-edge detour lemma & \texttt{reach\_cons\_unit\_iff} & (none) \\
SCC skew-symmetry & \texttt{sameSCC\_iff\_contrapositive} & \texttt{propext} \\
SCC equal truth value & \texttt{SameSCC.eval\_eq} & \texttt{propext} \\
Contradiction $\Rightarrow$ unsat & \texttt{contradiction\_implies\_unsat} & \texttt{propext} \\
Sat $\Rightarrow$ contradiction-free & \texttt{sat\_implies\_contradictionFree} & \texttt{propext} \\
Bounded reachability equiv. & \texttt{reachB\_iff\_reach} & \texttt{propext, Classical.choice, Quot.sound} \\
Boolean SCC equiv. & \texttt{sccB\_iff\_sameSCC} & \texttt{propext, Classical.choice, Quot.sound} \\
Condensation monotonicity & \texttt{sccOrd\_mono} & \texttt{propext, Classical.choice, Quot.sound} \\
Condensation exact equality & \texttt{sccOrd\_eq\_iff\_sameSCC} & \texttt{propext, Classical.choice, Quot.sound} \\
SCC topological order exists & \texttt{exists\_scc\_topo\_order} & \texttt{propext, Classical.choice, Quot.sound} \\
Abstract APT completeness & \texttt{sat\_of\_topo\_order} & \texttt{propext, Classical.choice, Quot.sound} \\
Canonical APT assignment sat & \texttt{aptAssign\_sat} & \texttt{propext, Classical.choice, Quot.sound} \\
Aspvall--Plass--Tarjan iff & \texttt{apt\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Unsat $\iff$ contradiction cycle & \texttt{unsat\_iff\_hasContradiction} & \texttt{propext, Classical.choice, Quot.sound} \\
Solver soundness & \texttt{solve2SAT\_sound} & \texttt{propext, Classical.choice, Quot.sound} \\
Solver unsatisfiability & \texttt{solve2SAT\_none\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Solver satisfiability & \texttt{solve2SAT\_isSome\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Unit-clause extension iff & \texttt{satisfiable\_cons\_unit\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Forced-false characterization & \texttt{forced\_false\_iff\_reach\_neg} & \texttt{propext, Classical.choice, Quot.sound} \\
Semantic entailment iff & \texttt{entails\_lit\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Forced-equal characterization & \texttt{forced\_eq\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Sat witness one-way chain & \texttt{satWitness\_one\_way\_chain} & \texttt{propext, Quot.sound} \\
3-variable cycle unsat & \texttt{unsatChain\_unsatisfiable} & \texttt{propext, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{TwoSAT.lean} (namespace \texttt{TwoSAT}; verbatim transcript in \texttt{anc/verification.log}). Totals: 16 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 3 using \texttt{[propext, Quot.sound]}, 10 using \texttt{[propext]}, 1 using no axioms, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.


\begin{thebibliography}{9}
\bibitem{apt1979}
B.~Aspvall, M.~F. Plass, and R.~E. Tarjan, ``A linear-time algorithm for testing the truth of certain quantified boolean formulas,'' \emph{Information Processing Letters}, vol.~8, no.~3, pp.~121--123, 1979.
\bibitem{even1976}
S.~Even, A.~Itai, and A.~Shamir, ``On the complexity of timetable and multicommodity flow problems,'' \emph{SIAM Journal on Computing}, vol.~5, no.~4, pp.~691--703, 1976.
\bibitem{krom1967}
M.~R. Krom, ``The decision problem for a class of first-order formulas in which all disjunctions are binary,'' \emph{Zeitschrift f\"ur mathematische Logik und Grundlagen der Mathematik}, vol.~13, no.~1--2, pp.~15--20, 1967.
\bibitem{moura2021}
L.~de Moura and S.~Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}